\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\hex}[1]{\textup{\texttt{#1}}}
\newcommand{\dstar}{d^{*}}

\title[Period 64 on the left edge of Rule 30]{Period 64 on the left edge of Rule 30\\ begins at exactly diagonal 2,107,985,255}
\author{Trevor Cappallo}
\date{December 5, 2026}

\begin{document}

\begin{abstract}
The diagonals parallel to the left edge of the Rule~30 pattern grown from a single black cell become periodic, with periods that are powers of two.
Wolfram listed the diagonals at which the period first reaches $2$, $4$, $8$, $16$ and $32$, and gave the next, for period $64$, only as a lower bound: diagonal $2{,}107{,}985{,}255$ at the earliest.
Work made public since September 2026 reduced the uncertainty to one bit.
The diagonal after the all-white diagonal $1{,}420{,}878{,}968$ settles to one of two complementary patterns, the choice is made by the transient part of the picture, and the period reaches $64$ at $2{,}107{,}985{,}255$ on one of the two branches only.
Every source we found leaves the pattern's own choice open.
We report an exact computation of the left edge through diagonal $2{,}107{,}990{,}015$, about $1.8\times10^{18}$ cell updates in which no cell is sampled, truncated or guessed.
It shows that the pattern takes that branch, so the period reaches $64$ at exactly diagonal $2{,}107{,}985{,}255$, and all diagonals up to that one are periodic from step $2{,}785{,}259{,}785$ on.
We give the settled patterns and the settling steps at the fork and at the doubling, confirm the hypothesis of a conditional theorem of Berzai, and describe the checks that were made, among them a second exact computation that is still running.
\end{abstract}

\maketitle

\section{Introduction}

Rule~30 is the cellular automaton $u^{t+1}_x=u^t_{x-1}\oplus(u^t_x\vee u^t_{x+1})$ on $x\in\mathbb Z$.
Throughout, the initial condition is a single black cell: $u^0_0=1$ and $u^0_x=0$ for $x\ne0$.
For $d\ge0$ the \emph{diagonal} $d$ is the sequence $D_d(t)=u^t_{d-t}$, $t\ge0$.
Diagonal $0$ is the left edge of the pattern, which is black on every step.
In this frame the rule reads
\begin{equation}\label{eq:frame}
D_d(t+1)=D_{d-2}(t)\oplus\bigl(D_{d-1}(t)\vee D_d(t)\bigr),\qquad D_{-1}=D_{-2}\equiv0,
\end{equation}
so a diagonal depends only on itself and on the two diagonals to its left.
It follows that every $D_d$ is eventually periodic, and its period is a power of two; Rowland \cite[Section~5]{Row06} derives this from a theorem of Jen \cite{Jen86}, and it is the starting point of \cite{GG12}.
Figure~\ref{fig:edge} shows the first $48$ diagonals.

\begin{figure}[t]
\centering
\includegraphics[width=0.52\textwidth]{fig_edge.pdf}
\caption{The left edge of Rule~30 in the diagonal frame. Column $d$ is the diagonal $D_d$ and row $t$ is the step, so the cell shown at $(t,d)$ is the cell at position $d-t$ on step $t$ of the usual picture. From the orange line down, diagonals $0$ to $d$ are all periodic. Diagonals $2$, $7$ and $28$ are frozen. The diagonals after them, $3$, $8$ and $29$, are the first of period $2$, $4$ and $8$, and the diagonals after those are black once settled. The white region at the top right lies outside the pattern.}
\label{fig:edge}
\end{figure}

\subsection*{Notation}
The \emph{label} $r_d$ of diagonal $d$ is the periodic sequence with $D_d(t)=r_d(t)$ for all large $t$, extended periodically to all integers $t$, and $p_d$ is its least period.
The \emph{settling step} $\tau_d$ is the least $\tau\ge0$ with $D_d(t)=r_d(t)$ for all $t\ge\tau$, and
\[
T_d=\max_{j\le d}\tau_j
\]
is the first step from which diagonals $0,\dots,d$ are all periodic. We call $T_d$ the \emph{front}; in \cite{Ber26} the front is $M_d=T_d-1$.
Diagonal $d$ is \emph{frozen} if $r_d\equiv0$.
A label is written as a hexadecimal word, most significant digit first: $r_d(s)$ is bit $s$ of the word, bit $0$ being the lowest, for steps $s$ counted from the single cell at step $0$ and taken modulo the length of the word. For instance the label \hex{6cbda353} has period $32$, with $r(0)=r(1)=1$ and $r(2)=r(3)=0$.

\subsection*{What was known}
The labels obey a recursion of their own.

\begin{lemma}[known]\label{lem:rec}
\begin{enumerate}
\item[(a)] $r_d(t+1)=r_{d-2}(t)\oplus\bigl(r_{d-1}(t)\vee r_d(t)\bigr)$ for all $d\ge0$ and all $t$, with $r_{-1}=r_{-2}\equiv0$.
\item[(b)] If diagonal $d-1$ is not frozen, then $r_d$ is determined by $r_{d-2}$ and $r_{d-1}$.
\item[(c)] If diagonal $f$ is frozen, then $r_{f-2}=r_{f-1}$ and $r_{f+1}(t+1)=r_{f-1}(t)\oplus r_{f+1}(t)$. Let $p=p_{f-1}$. If $r_{f-1}$ is black on an odd number of the steps $0,\dots,p-1$, this equation has two solutions, each of least period $2p$ and each the translate of the other by $p$ steps \emph{(a doubling)}. If the number is even, it has two solutions, complements of each other, each of period dividing $p$ \emph{(a fork)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are periodic in $t$ and agree for all large $t$ by \eqref{eq:frame}.
(b) At a step $s$ with $r_{d-1}(s)=1$ the disjunction in (a) is $1$, so $r_d(s+1)=1\oplus r_{d-2}(s)$, and (a) then gives $r_d(s+2),r_d(s+3),\dots$ in turn.
(c) With $r_f\equiv0$, (a) for diagonal $f$ reads $0=r_{f-2}(t)\oplus r_{f-1}(t)$, and (a) for diagonal $f+1$ is the stated equation. Summing it over $p$ consecutive steps gives $r_{f+1}(t+p)=r_{f+1}(t)\oplus\varepsilon$, where $\varepsilon$ is the parity of the number of black steps of $r_{f-1}$ in a period.
\end{proof}

Parts (a) and (b) are the stripe recursion of \cite{Ber26,Dib26,Pat26}. The doubling criterion in (c) is stated by Wolfram \cite[p.~871]{NKS} and proved by Rowland \cite[Proposition~2]{Row06}; the fork in the even case is part of the tree of labels of Gravner and Griffeath \cite[Sections~2.3 and~8]{GG12}.
Which of the two solutions in (c) the pattern takes is not determined by the labels to its left. It is decided by the transient part of the picture \cite[Lemma~3]{Row06}, \cite[Section~6]{Ber26}.
At a doubling this affects only the phase of what follows. At a fork the two solutions are different patterns, and all later labels depend on the choice.

Wolfram's notes \cite[p.~871]{NKS} list the diagonals at which the period first reaches $2$, $4$, $8$, $16$ and $32$ as $3$, $8$, $29$, $400$ and $87{,}867$, and continue with ``$64$ at $2{,}107{,}985{,}255$ or more''.
The frozen diagonals behind the first five entries are $2$, $7$, $28$, $399$ and $87{,}866$, all of them doublings.
Rowland \cite[Section~5]{Row06} pointed out the first frozen diagonal of even parity, $53{,}207$ in our numbering, after which the left side can depend on the initial condition, and Gravner and Griffeath \cite[Section~8]{GG12} locate the same first genuine branching in their tree. That the periods are unbounded is proved in \cite{Ner26}.

In September 2026 the recursion of Lemma~\ref{lem:rec} was run far beyond the reach of direct simulation.
Two code repositories \cite{Dib26,Pat26} independently made public, on 8 September according to the account in \cite{Ber26}, that the next frozen diagonal of the single-cell pattern after $87{,}866$ is
\[
\dstar=1{,}420{,}878{,}968
\]
and that it is a fork. With the label \hex{6cbda353} on diagonal $\dstar+1$ the next frozen diagonal is $2{,}107{,}985{,}254$, of odd parity, so that the period reaches $64$ at $2{,}107{,}985{,}255$, Wolfram's number. With the complementary label \hex{93425cac} the next frozen diagonal is $3{,}340{,}408{,}059$, again a fork.
Berzai \cite{Ber26} obtained the same integers independently, gave the recursion in closed form, and proved that the pattern takes the first branch provided its front crosses the three diagonals before $\dstar$ in a specified way (Section~\ref{sec:results}). He measured that hypothesis on models of the front driven by random bits, all $28$ of which take the first branch, and lists its proof as his first open problem.
Hallee \cite{Hal26} found the same fork and likewise notes that the branch is fixed by a bit of the transient.

The sources agree on what was missing. The status file of \cite{Pat26}, dated 24 November 2026, records the actual branch of the single-cell pattern as unresolved. The entry of \cite{Dib26} says that the pattern's own choice is inferred from the match with Wolfram's number and is not checked. In \cite{Ber26} it rests on a hypothesis supported by measurement only. A web page \cite{Mish26} reports a moving-band simulation that reads the deciding bit as $1$ at step $1{,}877{,}349{,}410$, without the program or its data. The OEIS entry A364239 \cite{OEIS} received the term $2{,}107{,}985{,}256$ (diagonals counted from $1$) on 23 October 2026 with no indication of method.
The deepest exact simulation of the left edge that we found in a public source reaches a depth of about $4\times10^7$ \cite{Ber26}.

\subsection*{Result}

\begin{theorem}[by exact computation]\label{thm:main}
Let $\dstar=1{,}420{,}878{,}968$ and $J=2{,}107{,}985{,}255$. For Rule~30 started from a single black cell:
\begin{enumerate}
\item[(a)] $r_{\dstar+1}=\hex{6cbda353}$, and $T_{\dstar+1}=1{,}877{,}349{,}410$.
\item[(b)] The frozen diagonals $d\le2{,}107{,}990{,}015$ are exactly $2$, $7$, $28$, $399$, $53{,}207$, $58{,}286$, $87{,}866$, $\dstar$ and $J-1$. Every diagonal $d<J$ has $p_d\le32$, and $p_J=64$.
\item[(c)] $r_J=\hex{b6e14797491eb868}$, and $T_J=2{,}785{,}259{,}785$.
\end{enumerate}
\end{theorem}

\begin{corollary}
The diagonals at which the period first reaches $2$, $4$, $8$, $16$, $32$ and $64$ are $3$, $8$, $29$, $400$, $87{,}867$ and $2{,}107{,}985{,}255$. The sixth entry of Wolfram's list is exact, and the seventh term of A364239 is correct.
\end{corollary}

Theorem~\ref{thm:main} is a computer-assisted statement. Its proof is the computation of Section~\ref{sec:comp}, whose logic is proved there (Lemmas~\ref{lem:det} to~\ref{lem:window}), together with the correctness of the programs and of the hardware that ran them. It has not been formalized. Section~\ref{sec:checks} lists the checks and says which one is not yet complete.

Part (b) needs the transient only through (a) and (c). Given the labels at the fork and at the doubling, the rest follows from Lemma~\ref{lem:rec}, which is how \cite{Ber26,Dib26,Hal26,Pat26} obtained the integers in (b) on the hypothesis of (a). The new information is the branch in (a), the phase in (c) and the settling steps.

\section{The computation}\label{sec:comp}

\begin{lemma}\label{lem:det}
\begin{enumerate}
\item[(i)] $D_d(t)=0$ for $t<d/2$.
\item[(ii)] For $a<b$, the cells $D_d(t+1)$ with $a\le d<b$ are a function of the cells $D_d(t)$ with $a-2\le d<b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $u^t_x=0$ for $x>t$, and $d-t>t$. (ii) is \eqref{eq:frame}.
\end{proof}

So a block of consecutive diagonals can be advanced knowing only the two diagonals on its left. A diagonal need not be touched before step $d/2$, and it need not be touched again once it and everything to its left are known to be periodic.
Since $T_d\approx1.3213\,d$ (Section~\ref{sec:results}), diagonal $d$ is live for about $0.82\,d$ steps, and the diagonals below $X$ cost about $0.41\,X^2$ cell updates in all.

\subsection*{Layout}
Diagonals are packed $64$ to a machine word, lowest diagonal in the lowest bit, so that \eqref{eq:frame} becomes
$v\leftarrow\bigl((v\ll2)\,|\,(w\gg62)\bigr)\oplus\bigl(v\,|\,(v\ll1)\,|\,(w\gg63)\bigr)$
for a word $v$ whose left neighbour is $w$.
The diagonals are divided into strips of $W=8192$, and time into blocks of $H=4096$ steps.
Strip $k$ holds the diagonals $kW\le d<(k+1)W$. It starts all white at a block boundary no later than step $kW/2-2$, where it is white by Lemma~\ref{lem:det}(i).
A \emph{tile} is one strip during one block. Tile $(k,\beta)$ needs the state of strip $k$ at the start of block $\beta$ and the two rightmost diagonals of strip $k-1$ during block $\beta$, which tile $(k-1,\beta)$ produces. The tiles with $k+\beta$ constant are therefore independent, and each such wavefront is computed in one launch of a GPU kernel.

\subsection*{Retirement}

\begin{lemma}[certificate of periodicity]\label{lem:cert}
Let $a<b$ and $E\ge64$. Suppose that $D_{a-2}$ and $D_{a-1}$ satisfy $D(t+64)=D(t)$ for all $t\ge E-64$, and that $D_d(E)=D_d(E-64)$ for $a\le d<b$. Then $D_d(t+64)=D_d(t)$ for all $t\ge E-64$ and all $a\le d<b$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:det}(ii) the state of the diagonals $a,\dots,b-1$ at step $t+1$ is a fixed function of their state at step $t$ and of $D_{a-2}(t)$, $D_{a-1}(t)$. The states at steps $E-64$ and $E$ are equal, and the two boundary cells at steps $E-64+i$ and $E+i$ are equal for every $i\ge0$. By induction on $i$ the states at steps $E-64+i$ and $E+i$ are equal.
\end{proof}

A strip is \emph{retired} at the end $E$ of a block when its state at step $E$ equals its state at step $E-64$ and the strip before it was retired at or before $E$; for strip $0$ the boundary is white. By Lemma~\ref{lem:cert} and induction over the strips, every diagonal of a retired strip satisfies $D_d(t+64)=D_d(t)$ for all $t\ge E-64$.
Its two rightmost diagonals over the $64$ steps before $E$ are kept, and they are the boundary of the next strip from then on. A retired strip is not computed again.
No other shortcut is taken. Until a cell is proved periodic in this way it is computed from the rule, and the diagonals to the right of the live strips are white by Lemma~\ref{lem:det}(i).
A diagonal whose period does not divide $64$ would keep its strip from ever retiring; the run ended with every strip retired.

\subsection*{Labels and settling steps}

\begin{lemma}\label{lem:tau}
Suppose $D_d(t+64)=D_d(t)$ for all large $t$. If $D_d(t)=D_d(t-64)$ for all $t\ge64$, then $\tau_d=0$. Otherwise $\tau_d=\ell_d-63$, where $\ell_d$ is the last step $t$ with $D_d(t)\ne D_d(t-64)$.
\end{lemma}

\begin{proof}
$D_d(t)=D_d(t-64)$ for every $t\ge\tau_d+64$, and if $\tau_d\ge1$ then $D_d(\tau_d-1)\ne r_d(\tau_d-1)=D_d(\tau_d+63)$.
\end{proof}

Thus $T_d+63$ is the largest $\ell_j$ with $j\le d$.
For each strip the GPU keeps the state at the start of each of its last six blocks, and the boundary cells it consumed during them.
When a strip retires, a separate program on the CPU recomputes its last two blocks from these (its last six, if the strip holds a diagonal whose label or front is to be reported), checks that it arrives at exactly the GPU's final state, and records every step in that window at which a diagonal differs from its value $64$ steps earlier.
The steps before the window are not needed:

\begin{lemma}\label{lem:window}
Suppose strip $k$ is retired at step $E$ and had started by step $E-2H$. Then some diagonal $d<(k+1)W$ has $\ell_d\ge E-H$.
\end{lemma}

\begin{proof}
Strip $k$ was not retired at step $E-H$. Either its state at step $E-H$ differs from its state at step $E-H-64$, and then one of its diagonals has $\ell_d\ge E-H$. Or strip $k-1$ was not yet retired at $E-H$. Retirement steps are multiples of $H$ and do not decrease with $k$, so strip $k-1$ was then retired at $E$ as well; it started no later than strip $k$, and the claim follows by induction on $k$. For $k=0$ only the first case occurs.
\end{proof}

Hence the largest $\ell_j$ over all diagonals up to the end of a retired strip is attained inside the recomputed windows, where it is found exactly. For a reported diagonal inside a strip, the program prints $T_d$ only if the windows decide it, and prints a warning otherwise. The label of a reported diagonal is read from the last $64$ recomputed steps.

\subsection*{The run}
The kernel is written in CUDA and driven from Python through CuPy; the recomputation is a C function.
The run covered the $257{,}323$ strips below diagonal $X=2{,}107{,}990{,}016$. It used $5.44\times10^{10}$ tiles, which is $2.85\times10^{16}$ word updates or $1.82\times10^{18}$ cell updates ($0.4106\,X^2$), on one consumer graphics card (NVIDIA GeForce RTX~5070~Ti), in $4.59$ hours of computing at about $1.7\times10^{12}$ word updates per second, between 20:45 UTC on 4 December and 07:38 UTC on 5 December 2026. It was stopped and resumed from its checkpoints seven times.
It reported $T_d$ at every $65{,}536$th diagonal ($32{,}166$ values), and the label and $T_d$ of $192$ consecutive diagonals around each of $53{,}208$, $58{,}287$, $87{,}867$, $\dstar+1$ and $J$ ($960$ diagonals).
All $257{,}323$ recomputations arrived at the GPU's state, and no warning was printed.

\section{Results}\label{sec:results}

Table~\ref{tab:frozen} lists the frozen diagonals of Theorem~\ref{thm:main}(b), and Table~\ref{tab:local} the labels and fronts around the fork and around the doubling.

\begin{table}[t]
\centering
\caption{The frozen diagonals $f$ of the single-cell pattern below diagonal $2{,}107{,}990{,}016$. ``Black'' is the number of black steps of $r_{f-1}$ in one period $p_{f-1}$. Labels are written as one period, except that two hexadecimal digits are used for periods $2$ and $4$.}
\label{tab:frozen}
\begin{tabular}{rcllrr}
\toprule
$f$ & black & kind & $r_{f+1}$ & $p_{f+1}$ & $T_{f+1}$\\
\midrule
$2$ & $1$ of $1$ & doubling & \hex{aa} & $2$ & $2$\\
$7$ & $1$ of $2$ & doubling & \hex{33} & $4$ & $2$\\
$28$ & $3$ of $4$ & doubling & \hex{4b} & $8$ & $31$\\
$399$ & $3$ of $8$ & doubling & \hex{9f60} & $16$ & $501$\\
$53{,}207$ & $6$ of $16$ & fork & \hex{3082} & $16$ & $71{,}116$\\
$58{,}286$ & $10$ of $16$ & fork & \hex{b5a7} & $16$ & $77{,}910$\\
$87{,}866$ & $5$ of $16$ & doubling & \hex{cf3030cf} & $32$ & $117{,}324$\\
$1{,}420{,}878{,}968$ & $20$ of $32$ & fork & \hex{6cbda353} & $32$ & $1{,}877{,}349{,}410$\\
$2{,}107{,}985{,}254$ & $17$ of $32$ & doubling & \hex{b6e14797491eb868} & $64$ & $2{,}785{,}259{,}785$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Fronts and labels around the fork $\dstar=1{,}420{,}878{,}968$ and around $J=2{,}107{,}985{,}255$.}
\label{tab:local}
\begin{tabular}{lrrl}
\toprule
$d$ & $T_d$ & $(T_d-1)\bmod 32$ & $r_d$\\
\midrule
$\dstar-4$ & $1{,}877{,}349{,}406$ & $29$ & \hex{92824282}\\
$\dstar-3$ & $1{,}877{,}349{,}406$ & $29$ & \hex{b792cb87}\\
$\dstar-2$ & $1{,}877{,}349{,}408$ & $31$ & \hex{dae372fa}\\
$\dstar-1$ & $1{,}877{,}349{,}408$ & $31$ & \hex{dae372fa}\\
$\dstar$ & $1{,}877{,}349{,}410$ & $1$ & \hex{00000000}\\
$\dstar+1$ & $1{,}877{,}349{,}410$ & $1$ & \hex{6cbda353}\\
$\dstar+2$ & $1{,}877{,}349{,}413$ & $4$ & \hex{ffffffff}\\
\midrule
$J-7$ & $2{,}785{,}259{,}783$ & $6$ & \hex{9b7d1f73}\\
$J-6$ & $2{,}785{,}259{,}785$ & $8$ & \hex{d6f59d4b}\\
$J-5$ & $2{,}785{,}259{,}785$ & $8$ & \hex{89110450}\\
$J-4$ & $2{,}785{,}259{,}785$ & $8$ & \hex{9b591672}\\
$J-3$ & $2{,}785{,}259{,}785$ & $8$ & \hex{ed91e45c}\\
$J-2$ & $2{,}785{,}259{,}785$ & $8$ & \hex{ed91e45c}\\
$J-1$ & $2{,}785{,}259{,}785$ & $8$ & \hex{00000000}\\
$J$ & $2{,}785{,}259{,}785$ & $8$ & \hex{b6e14797491eb868}\\
$J+1$ & $2{,}785{,}259{,}788$ & $11$ & \hex{ffffffff}\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{The fork}
Diagonals $\dstar-2$ and $\dstar-1$ carry the same label \hex{dae372fa}, which is black on $20$ steps of its period, so $\dstar$ is a fork, as in \cite{Ber26,Dib26,Hal26,Pat26}.
The exact computation gives the label of diagonal $\dstar+1$ as \hex{6cbda353}. Diagonals $0$ to $\dstar+1$ are all periodic from step $1{,}877{,}349{,}410$ on, the step reported in \cite{Mish26}.

The same branch follows a second way. In the notation of \cite{Ber26} the front $M_d=T_d-1$ \emph{moves} at $d$ if $M_d>M_{d-1}$ and \emph{stalls} otherwise.
Table~\ref{tab:local} gives $M_{\dstar-3}\equiv29$ modulo $32$, a move at $\dstar-2$ and a stall at $\dstar-1$.
This is exactly the hypothesis of the theorem of \cite[Section~6]{Ber26} on the branch at $\dstar$, which derives from it, from five cells of the labels $r_{\dstar-3}=\hex{b792cb87}$ and $r_{\dstar-2}=r_{\dstar-1}=\hex{dae372fa}$, and from \eqref{eq:frame}, that the front advances at $\dstar$ to a step congruent to $1$ and that the branch is \hex{6cbda353}.
So Theorem~\ref{thm:main}(a) is obtained twice from the computation: read off as the label of diagonal $\dstar+1$, and derived by Berzai's argument from the settling steps of the three diagonals before the fork. This settles the first open problem of \cite{Ber26} by computation; a proof that does not compute the transient is still missing.

\subsection*{The doubling}
Diagonals $J-3$ and $J-2$ carry the label \hex{ed91e45c}, black on $17$ steps of its period, so $J-1$ is a doubling and $p_J=64$.
The two candidates for $r_J$ are \hex{b6e14797491eb868} and its translate by $32$ steps, \hex{491eb868b6e14797}; \cite{Ber26} observes that the choice is made by the front's step modulo $64$, which the recursion cannot supply.
The computation gives \hex{b6e14797491eb868}.
The front moves to step $2{,}785{,}259{,}784$, which is $8$ modulo $64$, at diagonal $J-6$, five diagonals before the frozen one, and then stalls up to $J$. Modulo $32$ this is the history that seven of the eight models of \cite{Ber26} showed there.
Diagonals $0$ to $J$ are all periodic from step $T_J=2{,}785{,}259{,}785$ on.

\subsection*{The wall}
For Theorem~\ref{thm:main}(b) the labels of all diagonals are needed, not only of those reported.
At its retirement step $E$, a multiple of $64$, the state of a strip is $r_d(0)$ for its diagonals. Put these states side by side, and call the resulting configuration $R$.
By Lemma~\ref{lem:rec}(a) the map \eqref{eq:frame}, applied to all diagonals with a white boundary on the left, takes $R=(r_d(0))_d$ to $(r_d(1))_d$, and so on; $64$ applications give every label.
Because the run had been resumed, its final file holds the retirement states of the last $142{,}222$ strips only, from diagonal $942{,}907{,}392$ on.
For the diagonals below that, $R$ was computed from the rule alone: a direct simulation of the first $131{,}072$ diagonals to step $180{,}224$, where they are periodic, and from there the recursion of Lemma~\ref{lem:rec}(b), which met no frozen diagonal.
The composite configuration returns to itself after $64$ steps. Its diagonals that are white at all $64$ steps are the nine of Theorem~\ref{thm:main}(b), the first diagonal whose values at steps $s$ and $s+32$ differ is $J$, and its labels at the $960$ reported diagonals are the reported ones.
By Lemma~\ref{lem:rec}(b) a configuration that returns to itself after $64$ steps and carries the true labels on two consecutive diagonals carries the true label on the next one, unless the second of the two is frozen. The composite carries the true labels below diagonal $942{,}907{,}392$ by construction, and at $\dstar+1$ and $J$ by parts (a) and (c). So it is the true wall, and (b) follows.

\subsection*{The front}
Over the whole range the front keeps the pace $T_J/J=1.32129$ steps per diagonal: at the $32{,}166$ sampled diagonals $T_d-1.32129\,d$ stays between $-6.4\times10^4$ and $1.1\times10^4$ (Figure~\ref{fig:front}a). In the usual picture the boundary of the settled region therefore moves left by $1-1/1.32129=0.2432$ cells per step.
For comparison, \cite{Ber26} measures $1.321294$ steps per diagonal on models of the period-$32$ wall, and \cite[p.~871]{NKS} quotes about $0.252$ cells per step for the boundary between the repetitive and the irregular side, which may be defined differently.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_front.pdf}
\caption{(a) The front $T_d$ of the exact computation at its $32{,}166$ sampled diagonals, after subtracting a uniform advance of $T_J/J=1.32129$ steps per diagonal. (b) $T_d$ printed by eight moving-band runs minus the exact $T_d$ at the same diagonals (Remark~\ref{rem:band}). The two widest bands agree with the exact computation everywhere. Dashed lines mark the fork $\dstar$ and $J$.}
\label{fig:front}
\end{figure}

\section{Checks}\label{sec:checks}

\begin{enumerate}
\item \emph{Recomputation of every strip's last blocks.} All $257{,}323$ recomputations on the CPU end in the state the GPU reached. These are the blocks from which every reported number is read. They are a small part of the whole computation, and an error in an earlier tile would not be caught here.
\item \emph{A naive simulation.} A cell-by-cell simulation in the usual frame for $120{,}064$ steps, sharing no code with the other programs, reproduces the label and $T_d$ of all $576$ reported diagonals up to $87{,}935$, the sampled $T_{65{,}536}=87{,}463$, and the first seven rows of Table~\ref{tab:frozen}.
\item \emph{The wall.} The check described in Section~\ref{sec:results}: the retirement states of the $142{,}222$ strips from diagonal $942{,}907{,}392$ on continue the wall computed from the rule alone and form with it a configuration that returns to itself after $64$ steps. A corrupted final state of any of these strips would break this.
\item \emph{Moving-band runs.} Before the exact computation, the front was followed by a different program that simulates only a band of columns riding the front and feeds arbitrary values into the band's right end (Remark~\ref{rem:band}). Two such runs with bands $524{,}288$ columns wide and different fills print the same $T_d$ as the exact computation at all $32{,}166$ sampled diagonals, and the same label and $T_d$ at all $960$ reported diagonals, among them the rows of Table~\ref{tab:local}.
\item \emph{A second exact computation.} A second program, which shares no code with the GPU program, computes the same strips on the CPU, as separate processes that pass boundary streams from each strip to the next and freeze words by the test of Lemma~\ref{lem:cert}. Its bookkeeping of settling steps is that of the band program of check~(4). At the time of writing (10:51 UTC on 5 December 2026) it has retired the diagonals below $434{,}110{,}464$, about $4\%$ of the work, and agrees with the GPU run at all $6{,}624$ sampled and all $576$ reported diagonals that the two have in common. It needs about two more weeks. This note will be revised when it has passed $\dstar$ and $J$.
\item \emph{Other authors.} The branch agrees with the measured predictions of \cite{Ber26} and \cite{Mish26}, the step $T_{\dstar+1}$ with the one quoted in \cite{Mish26}, and the front's path at the fork with the one recorded in \cite{Ber26}.
\end{enumerate}

The GPU run was made once, on consumer hardware. What guards Theorem~\ref{thm:main} against a silent fault in a tile outside the recomputed windows is the agreement in checks~(3), (4) and~(6); check~(5) will give that agreement between two exact computations.

\section{Remarks}

\begin{remark}[moving bands]\label{rem:band}
The band program keeps only the columns from the first diagonal not yet proved periodic to a fixed distance east of it, retires words at the west end by the test of Lemma~\ref{lem:cert}, and lets new columns enter at the east end as white or pseudo-random cells. It is far cheaper than the exact computation, and it is not exact: once the east end of the band is inside the pattern, the entering cells are wrong.
Eight such runs were made, with bands of $131{,}072$, $262{,}144$ and $524{,}288$ columns. All eight give \hex{6cbda353} at $\dstar+1$.
The six narrower runs leave the exact $T_d$ between diagonals $4.7\times10^8$ and $1.7\times10^9$ and are $256$, $-224$, $-640$ (twice), $-1{,}408$ and $-1{,}632$ steps away from it at $J$ (Figure~\ref{fig:front}b). After each excursion a run relocks at a multiple of $32$ steps; in each run more than $99.8\%$ of the sampled offsets are multiples of $32$.
The two runs whose final offsets are odd multiples of $32$ print the other translate, \hex{491eb868b6e14797}, at $J$.
This is the behaviour described in \cite{Ber26}: the branch at a fork depends on the front's phase, which such models reproduce, while the phase at a doubling depends on one more bit of the front's clock, which they need not. It is also why agreement between runs with different fills is not by itself evidence of exactness: the two runs at width $262{,}144$ that agree with each other throughout are both $640$ steps off at $J$.
\end{remark}

\begin{remark}[no short certificate]
We know of no certificate for Theorem~\ref{thm:main}(a) that is cheaper to check than the computation is to repeat. By \cite[Section~6]{Ber26} the branch is one parity bit of the transient about $1.9\times10^9$ steps deep, and the labels alone do not fix it.
\end{remark}

\begin{remark}[the next doubling]
On the wall beyond $J$, \cite{Ber26} reports no further fork up to diagonal $10^{12}$ and estimates, from the statistics of consecutive labels, that the next doubling lies near $10^{19}$ to $10^{20}$; compare the heuristic of \cite[Section~8]{GG12}. The method of this note costs $0.41\,X^2$ cell updates and cannot reach it.
\end{remark}

\section*{Data and code}
\begin{sloppypar}
The source package of this note contains, in the folder \texttt{anc}: the GPU program (\texttt{gpu\_exact.py}, with its kernel \texttt{gx.cu} and the recomputation \texttt{replay.c}) and its complete output (\texttt{gpu\_main.log}); the programs of the wall check (\texttt{wall\_prefix.c}, \texttt{wall\_check.py}) and their reports; the naive check (\texttt{naive\_check.py}); the CPU program (\texttt{xstrip.c}, \texttt{run\_exact.py}) and its output so far; the band program (\texttt{band4.c}) and the outputs of the eight band runs; the script that draws the figures; and \texttt{manifest.json}, which describes every file and gives checksums, among them that of the final-state file ($270$~MB), which is not included.
The repository accepts only scripts and data files in that folder, so the five C and CUDA sources are packed verbatim in \texttt{c\_sources.py}, which writes them out when run.
\end{sloppypar}

\subsection*{Acknowledgments and disclosure}
The question arose from a study of periodic staircase paths in Rule~30 that the author carried out with Codex (OpenAI).
Claude (Anthropic) designed and wrote the programs used here, ran them on the author's computer, searched for prior work and drafted this note; the author posed the question and directed the work.
The note has not been refereed, and the second exact computation of Section~\ref{sec:checks} is not yet complete. Corrections, and pointers to any earlier determination of the branch, are welcome.


\begin{thebibliography}{9}

\bibitem{Ber26}
N.~Berzai, \emph{The left edge of Rule~30 without Rule~30: the stripe recursion, Wolfram's number $2{,}107{,}985{,}255$, and the forks beyond it}, note with code and data, 30 September 2026, revised 8 October 2026. \url{https://github.com/nateberzai-svg/rule30-left-edge}

\bibitem{Dib26}
Dibujaron, \emph{rule30}, code repository, 2026; \texttt{blueprint/crystals.md}, entry~55, dated 8 September 2026. \url{https://github.com/Dibujaron/rule30}

\bibitem{GG12}
J.~Gravner and D.~Griffeath, \emph{Robust periodic solutions and evolution from seeds in one-dimensional edge cellular automata}, Theoret. Comput. Sci. \textbf{466} (2012), 64--86. \href{https://doi.org/10.1016/j.tcs.2012.08.028}{doi:10.1016/j.tcs.2012.08.028}

\bibitem{Hal26}
L.~Hallee, \emph{rule30-open}, code repository, 2026; \texttt{findings/diagonals/doubling-gaps.md}, 2 November 2026. \url{https://github.com/lhallee/rule30-open}

\bibitem{Jen86}
E.~Jen, \emph{Global properties of cellular automata}, J. Stat. Phys. \textbf{43} (1986), 219--242. \href{https://doi.org/10.1007/BF01010579}{doi:10.1007/BF01010579}

\bibitem{Mish26}
\emph{Rule 30 and the ``or more'' question}, web page, 17 October 2026. \url{https://mishmesh.net/experiments/rule-30-or-more/}

\bibitem{Ner26}
T.~Nersissian, \emph{Diagonal periods and Newton supports of Rules 30, 86 and 135}, preprint, 2026. \href{https://arxiv.org/abs/2609.25077}{arXiv:2609.25077}

\bibitem{OEIS}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer Sequences}, sequence A364239. \url{https://oeis.org/A364239}

\bibitem{Pat26}
Patto1155, \emph{rule30-foundry}, code repository, 2026; \texttt{docs/STATUS.md}, 24 November 2026. \url{https://github.com/Patto1155/rule30-foundry}

\bibitem{Row06}
E.~S.~Rowland, \emph{Local nested structure in rule 30}, Complex Systems \textbf{16} (2006), 239--258. \href{https://doi.org/10.25088/ComplexSystems.16.3.239}{doi:10.25088/ComplexSystems.16.3.239}

\bibitem{NKS}
S.~Wolfram, \emph{A New Kind of Science}, Wolfram Media, Champaign, IL, 2002; notes to Chapter~2, ``Rule 30'', p.~871. \url{https://www.wolframscience.com/nks/notes-2-1--rule-30/}

\end{thebibliography}
\end{document}